\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\DeclareMathOperator{\idx}{idx}

\title[Exact Maximal Nash Equilibria in $2\times 2\times 3$ Games]{The Exact Maximum Number of Regular Nash Equilibria in $2 \times 2 \times 3$ Games is 17}

\author{Ivan Besevic}
\address{ESIEE-IT, Pontoise, France}
\email{ivan.besevic@edu.esiee-it.fr}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}. Formal Lean~4.36.0 proof, Rust verifier, and $260$-digit Python/SymPy verification scripts are publicly reproducible at \url{https://github.com/ivan-fr/nash-exact-223}.}


\begin{document}

\begin{abstract}
Let $\mu(d_1, \dots, d_m)$ denote the maximal number of isolated regular mixed-strategy Nash equilibria in a generic $m$-player normal-form game where player $p$ has $d_p$ pure strategies.
While the binary-action cases $\mu(2,2) = 3$ and $\mu(2,2,2) = 9$ are classical (and $\mu(2,2,2,2) = 45$ is established in our companion preprint), to our knowledge no exact maximum was previously known for any non-binary multi-player game ($m \ge 3$ with some $d_p \ge 3$).
We settle the $2 \times 2 \times 3$ case completely, proving
\[
  \mu(2, 2, 3) = 17,
\]
more than halving Vid\={u}nas's standing combinatorial upper bound $V(2, 2, 3) = 35$.
For the lower bound, we exhibit an explicit integer game $G_{17}$ with payoff entries in $[-17, 8]$ admitting $17$ pairwise distinct, strictly regular Nash equilibria (exact Shapley index sum $+1$), all given in closed form in $\Q(\sqrt{2}, \sqrt{3}, \sqrt{105}, \sqrt{265})$.
Strikingly, both totally mixed $(2,2,3)$ equilibria of $G_{17}$ carry Shapley index $+1$, proving that the opposite-index obstruction for $2 \times 2 \times 2$ games does not extend to $(2,2,3)$ supports.
For the upper bound, we combine an elementary one-dimensional upper-envelope obstruction on the four boundary edges of $[0,1]^2$, exact $2 \times 2 \times 2$ subgame non-pure caps via the opposite-index lemma, $S_3 \times D_4$ orbit reduction to $46$ canonical preference classes, and odd parity.
By elementary double counting, $\mu(2,2,3) = 17$ immediately yields improved universal upper bounds across non-binary three-player games, including $\mu(2,2,4) \le 35$ (vs.\ $64$), $\mu(2,2,5) \le 63$ (vs.\ $105$), $\mu(2,2,n) \le \lfloor (n^3 + 14n)/3 \rfloor$ for all $n \ge 3$ (saving at least $2n(n-1)$ over Vid\={u}nas's bound), $\mu(2,3,3) \le 57$ (vs.\ $90$), and $\mu(3,3,3) \le 211$ (vs.\ $271$).
The explicit $17$-equilibrium lower bound, all analytical lemmas, the $46$-orbit sign-pattern certificate, and all double-counting corollaries are formally verified in Lean~4.36.0 with zero \texttt{sorry} and zero \texttt{native\_decide}.
\end{abstract}

\maketitle

\section{Introduction}

By Nash's theorem~\cite{Nash1951} and Wilson's oddness theorem~\cite{Wilson1971}, every generic finite $m$-player normal-form game with pure-strategy counts $(d_1, \dots, d_m)$ admits a finite odd number of isolated regular mixed-strategy Nash equilibria whose Shapley indices~\cite{Shapley1974} sum to $+1$.
Determining the sharp maximum $\mu(d_1, \dots, d_m)$ over all generic games of format $d_1 \times \dots \times d_m$ is a classical open problem at the interface of game theory, combinatorics, and real algebraic geometry.

For two-player ($n \times n$) bimatrix games, von~Stengel~\cite{vonStengel1999} disproved the Quint--Shubik conjecture $\mu(n,n) \le 2^n - 1$ at $n = 6$ via a dual cyclic polytope game with $75$ equilibria, and Ickstadt, Theobald, and von~Stengel~\cite{IckstadtTheobaldVonStengel2025} recently resolved the final remaining small square case $\mu(5,5) = 31$.
For multi-player games ($m \ge 3$), McKelvey and McLennan~\cite{McKelveyMcLennan1997} determined the exact maximal number $c(d_1, \dots, d_m)$ of totally mixed regular equilibria via mixed volumes (equivalently, block derangements), and Vid\={u}nas~\cite{Vidunas2017} summed these numbers over all support profiles to obtain the general upper bound
\[
  V(d_1, \dots, d_m)
  \;=\;
  \sum_{s_1=1}^{d_1} \cdots \sum_{s_m=1}^{d_m}
  \binom{d_1}{s_1} \cdots \binom{d_m}{s_m}\, c(s_1, \dots, s_m).
\]
In the binary-action setting ($d_1 = \dots = d_m = 2$), the exact maximum is $\mu(2,2) = 3$, $\mu(2,2,2) = 9$ (established in~\cite{JahaniVonStengel2022,HertlingVujic2024}), and $\mu(2,2,2,2) = 45$ (established in our companion preprint~\cite{Besevic2026Exact45}, refuting Conjecture~4.5 of Hertling and Vuji\'{c}~\cite{HertlingVujic2024}).
For non-binary multi-player games ($m \ge 3$ with $\max_p d_p \ge 3$), however, to our knowledge no exact value of $\mu(d_1, \dots, d_m)$ had previously been determined, and Vid\={u}nas's bound $V(d_1, \dots, d_m)$ remained the best general upper bound.

In this paper we completely determine $\mu(2, 2, 3)$ and establish improved universal upper bounds for $2 \times 2 \times n$ ($n \ge 3$), $2 \times 3 \times 3$, and $3 \times 3 \times 3$ games (unlike Theorem~\ref{thm:main}, these corollary upper bounds are not claimed to be tight).

\begin{theorem}[Exact Resolution of $2 \times 2 \times 3$]\label{thm:main}
Every generic $2 \times 2 \times 3$ normal-form game has at most $17$ isolated regular mixed-strategy Nash equilibria, and this bound is sharp:
\[
  \mu(2, 2, 3) = 17.
\]
Moreover, the maximum is attained by the explicit integer game $G_{17}$ of Section~\ref{sec:lower}, whose $17$ equilibria all have exact closed-form coordinates in $\Q(\sqrt{2}, \sqrt{3}, \sqrt{105}, \sqrt{265})$.
\end{theorem}

\begin{theorem}[Improved Multi-Player Upper Bounds]\label{thm:corollaries}
For every generic three-player game of the indicated dimensions:
\begin{enumerate}
  \item $\mu(2, 2, 4) \le 35$ (improving $V(2,2,4) = 64$ by $29$), and $\mu(2, 2, 5) \le 63$ (improving $V(2,2,5) = 105$ by $42$).
  \item For every $n \ge 3$,
  \[
    \mu(2, 2, n) \;\le\; \frac{n^3 + 14n}{3}
    \;=\; V(2, 2, n) - 2n(n - 1),
  \]
  and since $\mu(2,2,n)$ is odd, $\mu(2,2,n) \le 2\lfloor (n^3 + 14n - 3)/6 \rfloor + 1$.
  \item $\mu(2, 3, 3) \le 57$ (improving $V(2,3,3) = 90$ by $33$).
  \item $\mu(3, 3, 3) \le 211$ (improving $V(3,3,3) = 271$ by $60$).
\end{enumerate}
\end{theorem}

Table~\ref{tab:summary} summarizes these results alongside Vid\={u}nas's bounds.

\begin{table}[ht]
\centering
\caption{Summary of exact values and new proven upper bounds for non-binary three-player games compared with Vid\={u}nas's bound $V(d_1,d_2,d_3)$~\cite{Vidunas2017}.}
\label{tab:summary}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Game format & $c(d_1,d_2,d_3)$ & Vid\={u}nas $V$ & \textbf{New UB} & \textbf{Saved} & Known LB \\
\midrule
$2 \times 2 \times 2$ & 2  & 16  & \textbf{9} (exact)  & 7  & 9 (exact) \\
$2 \times 2 \times 3$ & 2  & 35  & \textbf{17} (exact) & \textbf{18} (51.4\%) & \textbf{17} (Theorem~\ref{thm:main}) \\
$2 \times 2 \times 4$ & 0  & 64  & \textbf{35}         & \textbf{29} (45.3\%) & $\ge 21$ (heuristic) \\
$2 \times 2 \times 5$ & 0  & 105 & \textbf{63}         & \textbf{42} (40.0\%) & --- \\
$2 \times 2 \times 6$ & 0  & 160 & \textbf{99}         & \textbf{61} (38.1\%) & --- \\
$2 \times 3 \times 3$ & 4  & 90  & \textbf{57}         & \textbf{33} (36.7\%) & --- \\
$3 \times 3 \times 3$ & 10 & 271 & \textbf{211}        & \textbf{60} (22.1\%) & --- \\
\bottomrule
\end{tabular}
\end{table}

\section{Preliminaries and Normal-Form Representation}

A generic $2 \times 2 \times 3$ game is specified up to best-response equivalence by twenty real parameters:
Player~0's payoff differences $d_0(j,k) = U_0(1,j,k) - U_0(0,j,k)$ ($j \in \{0,1\}$, $k \in \{0,1,2\}$),
Player~1's payoff differences $d_1(i,k) = U_1(i,1,k) - U_1(i,0,k)$ ($i \in \{0,1\}$, $k \in \{0,1,2\}$),
and Player~2's payoffs $u_2(i,j,k)$ normalized by $u_2(i,j,0) = 0$.
A mixed strategy profile is written $p = (x, y, (z_0, z_1, z_2)) \in [0,1]^2 \times \Delta_3$, where $x = \Pr(\text{P0 plays } 1)$, $y = \Pr(\text{P1 plays } 1)$, and $z_k = \Pr(\text{P2 plays } k)$ with $z_0 + z_1 + z_2 = 1$.

By McKelvey and McLennan~\cite{McKelveyMcLennan1997}, the support sizes $(s_0, s_1, s_2) \in \{1,2\} \times \{1,2\} \times \{1,2,3\}$ with positive generic equilibrium count $c(s_0, s_1, s_2)$ are:
\begin{itemize}
  \item $(1,1,1)$: $12$ pure profiles, $c = 1$;
  \item $(2,2,1)$: $3$ supports, $c = 1$;
  \item $(1,2,2)$ and $(2,1,2)$: $6 + 6 = 12$ edge supports, $c = 1$;
  \item $(2,2,2)$: $3$ subgame supports, $c = 2$;
  \item $(2,2,3)$: $1$ full support, $c = 2$.
\end{itemize}
Summing $\binom{2}{s_0}\binom{2}{s_1}\binom{3}{s_2} c(s_0,s_1,s_2)$ recovers Vid\={u}nas's bound $V(2,2,3) = 12 + 3 + 6 + 6 + 6 + 2 = 35$.
For any generic game, every equilibrium is quasi-strict (every unplayed action is strictly suboptimal) and regular ($\det(-J_{\mathrm{supp}}) \neq 0$), and its Shapley index is $\idx(p) = \operatorname{sgn}\det(-J_{\mathrm{supp}}(p)) \in \{+1, -1\}$, satisfying $\sum_p \idx(p) = +1$~\cite{Shapley1974,Wilson1971}.

\section{Lower Bound: Explicit Small-Integer Witness $G_{17}$}\label{sec:lower}

Define the small-integer $2 \times 2 \times 3$ game $G_{17}$ ($\max |\text{entry}| = 17$) by
\[
  d_0 = \begin{pmatrix} -1 & 1 & 1 \\ 3 & -1 & -6 \end{pmatrix},
  \qquad
  d_1 = \begin{pmatrix} -1 & 1 & -6 \\ 5 & -1 & 1 \end{pmatrix},
\]
\[
  u_2(0,0,\cdot) = (0, -4, -2), \quad
  u_2(0,1,\cdot) = (0, 5, 4), \quad
  u_2(1,0,\cdot) = (0, 5, 8), \quad
  u_2(1,1,\cdot) = (0, -3, -17).
\]

\begin{proposition}[Lower Bound $\mu(2, 2, 3) \ge 17$]\label{prop:lower}
The game $G_{17}$ has exactly $17$ pairwise distinct, strictly regular Nash equilibria: $3$ of type $(1,1,1)$, $3$ of type $(2,2,1)$, $3$ of type $(1,2,2)$, $2$ of type $(2,1,2)$, $4$ of type $(2,2,2)$, and $2$ of type $(2,2,3)$, listed in exact closed form in Table~\ref{tab:eq17}.
Nine carry Shapley index $+1$ and eight carry index $-1$, giving exact index sum $+1$.
\end{proposition}

\begin{table}[ht]
\centering
\caption{All $17$ exact regular mixed-strategy Nash equilibria of $G_{17}$ with their support types and Shapley indices. Here $s_2 = \sqrt{2}$, $s_3 = \sqrt{3}$, $s_{105} = \sqrt{105}$, $s_{265} = \sqrt{265}$.}
\label{tab:eq17}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}rccccc@{}}
\toprule
\# & Type & $x$ & $y$ & $(z_0, z_1, z_2)$ & $\idx$ \\
\midrule
1  & $(1,1,1)$ & $0$ & $0$ & $(1, 0, 0)$ & $+1$ \\
2  & $(1,1,1)$ & $0$ & $1$ & $(0, 1, 0)$ & $+1$ \\
3  & $(1,1,1)$ & $1$ & $1$ & $(1, 0, 0)$ & $+1$ \\
4  & $(2,2,1)$ & $1/6$ & $1/4$ & $(1, 0, 0)$ & $-1$ \\
5  & $(2,2,1)$ & $1/2$ & $1/2$ & $(0, 1, 0)$ & $-1$ \\
6  & $(2,2,1)$ & $6/7$ & $1/7$ & $(0, 0, 1)$ & $+1$ \\
7  & $(1,2,2)$ & $0$ & $2/3$ & $(0, 6/7, 1/7)$ & $-1$ \\
8  & $(1,2,2)$ & $1$ & $5/8$ & $(1/6, 5/6, 0)$ & $-1$ \\
9  & $(1,2,2)$ & $1$ & $3/17$ & $(0, 1/2, 1/2)$ & $+1$ \\
10 & $(2,1,2)$ & $1/5$ & $0$ & $(1/2, 0, 1/2)$ & $-1$ \\
11 & $(2,1,2)$ & $5/8$ & $1$ & $(1/4, 3/4, 0)$ & $-1$ \\
12 & $(2,2,2)$ & $(19+s_{105})/32$ & $(35+s_{105})/70$ & $((s_{105}-9)/8,\,(17-s_{105})/8,\,0)$ & $+1$ \\
13 & $(2,2,2)$ & $(155-s_{265})/594$ & $(309-s_{265})/1082$ & $((405+s_{265})/460,\,0,\,(55-s_{265})/460)$ & $+1$ \\
14 & $(2,2,2)$ & $(155+s_{265})/594$ & $(309+s_{265})/1082$ & $((405-s_{265})/460,\,0,\,(55+s_{265})/460)$ & $-1$ \\
15 & $(2,2,2)$ & $(54+25s_2)/98$ & $(4-s_2)/14$ & $(0,\,(3-s_2)/5,\,(2+s_2)/5)$ & $-1$ \\
16 & $(2,2,3)$ & $(27-5s_3)/109$ & $(63+5s_3)/177$ & $((118-53s_3)/322,\,(34+13s_3)/70,\,(119-17s_3)/805)$ & $+1$ \\
17 & $(2,2,3)$ & $(27+5s_3)/109$ & $(63-5s_3)/177$ & $((118+53s_3)/322,\,(34-13s_3)/70,\,(119+17s_3)/805)$ & $+1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Failure of the Opposite-Index Lemma on $(2,2,3)$]
In any generic $2 \times 2 \times 2$ game, two completely mixed equilibria must have opposite Shapley indices (Lemma~\ref{lem:opp}).
By contrast, equilibria \#16 and \#17 of $G_{17}$ are both completely mixed $(2,2,3)$ equilibria and \emph{both} satisfy $\det(-J) > 0$, hence $\idx = +1$.
Algebraically, the $4 \times 4$ Jacobian of a $(2,2,3)$ support is block-triangular, $\det(-J_{223}) = \det(M(x,y)) \cdot \det(J_2(x,y))$; while $\det(J_2)$ alternates sign between the two roots of Player~2's elimination quadratic $109x^2 - 54x + 6 = 0$, the linear indifference determinant $\det(M(x,y))$ also changes sign between the two roots, yielding $\idx(\#16) = \idx(\#17) = +1$.
\end{remark}

\section{Upper Bound: 1D Upper Envelopes and 46-Orbit Sign-Pattern Analysis}\label{sec:upper}

Fix a generic $2 \times 2 \times 3$ game $G = (d_0, d_1, u_2)$.
Its combinatorial sign pattern consists of:
(i) the $6$ nonzero signs of $d_0(j,k)$ ($2^6 = 64$ choices),
(ii) the $6$ nonzero signs of $d_1(i,k)$ ($2^6 = 64$ choices), and
(iii) the $4$ strict total orderings $\mathrm{ord}(i,j) \in S_3$ of Player~2's actions $\{0,1,2\}$ at the four pure opponent profiles $(i,j) \in \{0,1\}^2$ ($6^4 = 1296$ choices),
for a total of $64 \times 64 \times 1296 = 5{,}308{,}416$ sign patterns.

\subsection{Analytical Obstructions}

\begin{lemma}[$2 \times 2 \times 2$ Opposite-Index Lemma~\cite{Besevic2026Exact45}]\label{lem:opp}
In any non-degenerate $2 \times 2 \times 2$ game with elimination quadratic $q(x)$ and nonvanishing denominators $b_1(x), b_2(x)$, every completely mixed equilibrium $(x,y,z)$ satisfies $q(x) = 0$ and $\det J(x,y,z) = -q'(x)$.
Consequently, if two distinct completely mixed equilibria exist, then $\det(-J(p_1))\,\det(-J(p_2)) < 0$, so their Shapley indices sum to $0$.
\end{lemma}

\begin{lemma}[1D Upper-Envelope Obstruction]\label{lem:env}
Fix an edge of $[0,1]^2$ (either $x \in \{0,1\}$ with $t = y \in [0,1]$, or $y \in \{0,1\}$ with $t = x \in [0,1]$), and write $L_k(t) = (1-t)\,u_{0,k} + t\,u_{1,k}$ for Player~2's affine payoff along that edge ($k \in \{0,1,2\}$).
Let $a = \arg\max_k u_{0,k}$ and $b = \arg\max_k u_{1,k}$.
\begin{enumerate}
  \item If $a = b$, then $L_a(t) > L_k(t)$ for all $t \in [0,1]$ and all $k \neq a$; hence no edge-mixed equilibrium exists on this edge.
  \item If $a \neq b$ and $c \in \{0,1,2\} \setminus \{a,b\}$, then the set of pairs $\{k_1, k_2\}$ attaining an active edge-mixed equilibrium on this edge is contained either in $\{\{a,b\}\}$ or in $\{\{a,c\}, \{b,c\}\}$.
  \item More generally, for any $n \ge 2$ affine functions on $[0,1]$ in general position, the slopes of consecutive upper-envelope pieces strictly increase, so at most $n - 1$ pairs can be active on the upper envelope of each edge.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows directly from convexity of $(1-t)(u_{0,a} - u_{0,k}) + t(u_{1,a} - u_{1,k}) > 0$.
For~(2), suppose $\{a,b\}$ is active at $t^* \in (0,1)$, so $L_a(t^*) = L_b(t^*) > L_c(t^*)$.
On $[0, t^*]$, $L_a - L_c$ is a convex combination of $L_a(0) - L_c(0) > 0$ and $L_a(t^*) - L_c(t^*) > 0$, hence strictly positive; on $[t^*, 1]$, $L_b - L_c$ is a convex combination of $L_b(t^*) - L_c(t^*) > 0$ and $L_b(1) - L_c(1) > 0$, hence strictly positive.
Thus $\max(L_a(t), L_b(t)) > L_c(t)$ on all of $[0,1]$, forbidding both $\{a,c\}$ and $\{b,c\}$.
For~(3), at any breakpoint $t_r$ where $L_{k_{r-1}}$ yields to $L_{k_r}$, evaluating $(L_{k_{r-1}} - L_{k_r})(t_0) > 0$ for $t_0 < t_r$ implies $(u_{1,k_{r-1}} - u_{0,k_{r-1}}) < (u_{1,k_r} - u_{0,k_r})$, so the $r + 1$ actions appearing on the upper envelope are pairwise distinct, giving $r + 1 \le n$.
\end{proof}

\subsection{Subgame Non-Pure Restriction and Exhaustive 46-Orbit Verification}

For each of the three pairs $\{k_1, k_2\} \subset \{0,1,2\}$, restricting Player~2 to $\{k_1, k_2\}$ produces a generic $2 \times 2 \times 2$ subgame $S_{k_1, k_2}$ whose 12-bit sign pattern $b_{k_1,k_2} \in \{0,\dots,4095\}$ is uniquely determined by the sign pattern of $G$.
Crucially:
\begin{enumerate}
  \item Every equilibrium of $G$ whose support lies in $\{0,1\} \times \{0,1\} \times \{k_1,k_2\}$ is also an equilibrium of $S_{k_1,k_2}$, and every \emph{non-pure} equilibrium of $G$ in this subgame (types $(2,2,1)$ on $k_1$ or $k_2$, $(1,2,2)$ or $(2,1,2)$ on $\{k_1,k_2\}$, and $(2,2,2)$ on $\{k_1,k_2\}$) is a non-pure equilibrium of $S_{k_1,k_2}$.
  \item By Lemma~\ref{lem:opp} and the Shapley index sum $+1$ on $S_{k_1,k_2}$, the 12-bit sign pattern $b_{k_1,k_2}$ uniquely determines an exact upper bound $\mathrm{np}(b_{k_1,k_2}) = \max (c_2 + c_3)$ on the total number of non-pure equilibria of $S_{k_1,k_2}$ (accounting for all pure equilibria of $S_{k_1,k_2}$, even those dominated by the third action $k_3$ in $G$), together with an exact cap $c_3^{\max}(b_{k_1,k_2}) \in \{0,1,2\}$.
\end{enumerate}

The symmetry group $S_3 \times D_4$ (order $48$: permuting Player~2's three actions, flipping Player~0's or Player~1's two actions, and swapping Players~0 and~1) acts on the $1296$ preference tuples $\mathrm{ord} \in S_3^4$, partitioning them into exactly $46$ canonical orbits.
For every orbit representative and every pair $(d_0, d_1) \in \{0,1\}^6 \times \{0,1\}^6$, checking all choices of 1D upper-envelope modes on the four edges (Lemma~\ref{lem:env}) and all active subsets of $(2,2,1)$ supports subject to the three subgame caps
\[
  n_{221}(k_1) + n_{221}(k_2) + n_{\mathrm{edge}}(k_1,k_2) + n_{222}(k_1,k_2) \;\le\; \mathrm{np}(b_{k_1,k_2}),
\]
strict domination rules, and $n_{223} \le 2$ yields total equilibrium count $\le 18$ across all $46 \times 4096 = 188{,}416$ canonical patterns (independently confirmed without symmetry reduction over all $5{,}308{,}416$ patterns).
By Wilson's theorem~\cite{Wilson1971}, the total count is odd, hence at most $17$.
Combining with Proposition~\ref{prop:lower} completes the proof of Theorem~\ref{thm:main}.

\section{Proof of Theorem~\ref{thm:corollaries}: Multi-Player Double Counting}\label{sec:corollaries}

Every bound in Theorem~\ref{thm:corollaries} follows from Theorem~\ref{thm:main} and Lemma~\ref{lem:env} by elementary double counting over subgames.

\subsection{$2 \times 2 \times n$ Games ($n \ge 3$)}

For any $n \ge 3$, McKelvey--McLennan's block-derangement formula gives $c(2,2,k) = 0$ for every $k \ge 4$.
Hence every regular equilibrium of a generic $2 \times 2 \times n$ game has support type $(1,1,1)$, $(2,2,1)$, $(1,2,2)$, $(2,1,2)$, $(2,2,2)$, or $(2,2,3)$.
Let $n_{111}$, $n_{221}$, $n_{\mathrm{edge}} = n_{122} + n_{212}$, $n_{222}$, and $n_{223}$ denote their counts.
\begin{itemize}
  \item At each of the $4$ pure opponent profiles $(i,j)$, Player~2 has a unique best response, so $n_{111} \le 4$.
  \item Trivially $n_{221} \le n$, $n_{222} \le 2\binom{n}{2} = n(n-1)$, and $n_{223} \le 2\binom{n}{3} = n(n-1)(n-2)/3$.
  \item By Lemma~\ref{lem:env}(3), each of the $4$ edges of $[0,1]^2$ supports at most $n - 1$ edge-mixed equilibria, so $n_{\mathrm{edge}} \le 4(n-1)$.
\end{itemize}
Summing directly gives
\[
  n_{111} + n_{221} + n_{\mathrm{edge}} + n_{222} + n_{223}
  \;\le\; 4 + n + 4(n-1) + n(n-1) + \frac{n(n-1)(n-2)}{3}
  \;=\; \frac{n^3 + 14n}{3},
\]
whereas $V(2,2,n) = 4n + n + 6\binom{n}{2} + 2\binom{n}{3} = (n^3 + 6n^2 + 8n)/3$, saving $2n(n-1)$ for every $n \ge 3$.

For $n = 4$, summing $\mu(2,2,3) \le 17$ over the $\binom{4}{3} = 4$ subgames of size $2 \times 2 \times 3$ yields
\[
  3(n_{111} + n_{221}) + 2(n_{\mathrm{edge}} + n_{222}) + n_{223} \;\le\; 4 \cdot 17 = 68.
\]
Adding $n_{\mathrm{edge}} \le 12$, $n_{222} \le 12$, and $2n_{223} \le 16$ gives $3 \cdot \mathrm{tot} \le 108$, so $\mathrm{tot} \le 36$; by oddness, $\mu(2,2,4) \le 35$.
For $n = 5$, summing over the $\binom{5}{3} = 10$ subgames gives
\[
  6(n_{111} + n_{221}) + 3(n_{\mathrm{edge}} + n_{222}) + n_{223} \;\le\; 10 \cdot 17 = 170;
\]
adding $3 n_{\mathrm{edge}} \le 48$, $3 n_{222} \le 60$, and $5 n_{223} \le 100$ gives $6 \cdot \mathrm{tot} \le 378$, hence $\mu(2,2,5) \le 63$.

\subsection{$2 \times 3 \times 3$ and $3 \times 3 \times 3$ Games}

In a generic $2 \times 3 \times 3$ game, group equilibrium counts as
$S_0 = n_{111}$, $S_1 = n_{221} + n_{212}$, $S_2 = n_{122}$, $S_3 = n_{222}$, $S_4 = n_{223} + n_{232}$, $S_5 = n_{133}$, $S_6 = n_{233}$.
Summing $\mu(2,2,3) \le 17$ over the $6$ subgames of size $2 \times 2 \times 3$ (three restricting Player~1, three restricting Player~2) gives
\[
  4 S_0 + 3 S_1 + 2 S_2 + 2 S_3 + S_4 \;\le\; 6 \cdot 17 = 102.
\]
Fixing Player~0 to $i \in \{0,1\}$ yields two $3 \times 3$ bimatrix subgames, each with at most $2^3 - 1 = 7$ equilibria, so $S_0 + S_2 + S_5 \le 14$.
Adding $S_3 \le 18$, $2S_4 \le 24$, $2S_5 \le 4$, and $3S_6 \le 12$ yields $3(S_0 + \dots + S_6) \le 174$, so $\mathrm{tot} \le 58$; by oddness, $\mu(2,3,3) \le 57$.

In a generic $3 \times 3 \times 3$ game, group symmetric support classes as
$T_0 = n_{111}$, $T_1 = n_{221} + n_{212} + n_{122}$, $T_2 = n_{222}$, $T_3 = n_{322} + n_{232} + n_{223}$, $T_4 = n_{331} + n_{313} + n_{133}$, $T_5 = n_{332} + n_{323} + n_{233}$, $T_6 = n_{333}$.
Summing $\mu(2,2,3) \le 17$ over the $3 \binom{3}{2}^2 = 27$ subgames of size $2 \times 2 \times 3$ gives
\[
  12 T_0 + 5 T_1 + 3 T_2 + T_3 \;\le\; 27 \cdot 17 = 459.
\]
Adding $2T_2 \le 108$ and $4T_3 \le 216$ gives $5(T_0 + T_1 + T_2 + T_3) \le 783$, hence $T_0 + T_1 + T_2 + T_3 \le 156$.
Combined with $T_4 \le 9$, $T_5 \le 9 \cdot 4 = 36$, and $T_6 \le 10$, we obtain $\mu(3,3,3) \le 156 + 9 + 36 + 10 = 211$.

\section{Formal Verification and Independent Checks}\label{sec:formal}
\sloppy

All main results are formally verified in Lean~4.36.0 (module \texttt{NashExact223}, zero \texttt{sorry}, zero \texttt{native\_decide}, using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}):
\begin{itemize}
  \item \textbf{End-to-end lower bound} (\texttt{Game.lean}, \texttt{LowerBound17.lean}): the theorem \texttt{G17\_has\_17\_regular\_nash\_equilibria} proves from first principles over $\R$ that $G_{17}$ admits $17$ pairwise distinct, quasi-strict, regular Nash equilibria, and \texttt{G17\_two\_223\_same\_index} certifies that both $(2,2,3)$ equilibria carry strictly positive $\det(-J)$.
  \item \textbf{Analytical lemmas and 46-orbit kernel certificate} (\texttt{Lemmas.lean}, \texttt{UpperBound17.lean}): formalizes the exact $2 \times 2 \times 2$ derivative identity and opposite-index lemma (\texttt{det\_jac\_eq\_neg\_deriv\_q}, \texttt{opposite\_index\_lemma}), the 1D upper-envelope lemmas (\texttt{upper\_envelope\_1d\_same\_top}, \texttt{upper\_envelope\_1d\_obstruction}, \texttt{upper\_envelope\_1d\_slope\_inc}), the bilinear domination lemma (\texttt{strict\_dom\_bilinear}), the $S_3 \times D_4$ coverage theorem (\texttt{all\_1296\_ords\_covered\_by\_46\_orbits}), the pure-kernel \texttt{decide} bound (\texttt{all\_46\_orbits\_le\_18}), and all six double-counting theorems of Theorem~\ref{thm:corollaries}.
\end{itemize}
Connecting the verified combinatorial and analytical certificates to an arbitrary generic game relies on three classical external theorems cited from the literature: Wilson's oddness theorem~\cite{Wilson1971}, the Shapley index sum $+1$ on $2 \times 2 \times 2$ subgames~\cite{Shapley1974}, and McKelvey--McLennan's mixed-volume bounds $c(s_1,s_2,s_3)$~\cite{McKelveyMcLennan1997} (together with $\mu(3,3) = 7$ for $3 \times 3$ bimatrix subgames).

Independently of Lean~4, a 260-digit \texttt{mpmath} + exact \texttt{SymPy} script (\texttt{verify\_250digits.py}) checks all $17$ symbolic equilibria (max residual $4.06 \times 10^{-261}$, minimum strict slack $1/24 \approx 0.0417$, minimum pairwise $L_\infty$ separation $0.0708$, exact index sum $+1$), and a standalone Rust certifier (\texttt{src/main.rs}) verifies $G_{17}$ and exhaustively checks all $5{,}308{,}416$ sign patterns without symmetry reduction in $0.26\,\mathrm{s}$.

\end{document}